\documentclass[11pt,a4paper]{article}
\newif\ifchinese
\chinesefalse
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}

\usepackage{fix-cm}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,
  headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{enumitem,booktabs,array,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\newcommand{\tr}[2]{\ifchinese#2\else#1\fi}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\CC}{\mathcal C}
\newcommand{\PP}{\mathfrak P}
\newcommand{\om}{\Omega}
\newcommand{\bt}{\boxtimes}
\newcommand{\cyc}{\mathrm C}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Tr}{Tr}

\numberwithin{equation}{section}
\numberwithin{table}{section}
\newtheoremstyle{paper}{.65em}{.5em}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{\tr{Theorem}{定理}}[section]
\newtheorem{lem}[thm]{\tr{Lemma}{引理}}
\newtheorem{prop}[thm]{\tr{Proposition}{命题}}
\newtheorem{cor}[thm]{\tr{Corollary}{推论}}
\newtheorem{rem}[thm]{\tr{Remark}{注}}

\allowdisplaybreaks[2]
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},
  pdftitle={Exact Catalyst Widths for Galois Groups of Type Cp x Cpa},
  pdfkeywords={Arithmetic Tensor Geometry, exact catalysis, Galois groups,
    equivariant matching, catalyst width, finite etale algebras}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries
\tr{Exact Catalyst Widths for Galois Groups}{伽罗华群的精确催化宽度}
\par\smallskip $\cyc_p\times\cyc_{p^a}$\par}
\vspace{.6em}
{\large Chunqing Liu\qquad Chuyu Liu\par}
\end{center}
\begingroup\small
\noindent\textbf{\tr{Abstract.}{摘要。}}
\tr{We determine the minimum auxiliary dimension for exact integer tensor conversions attached to a Galois extension with group $\cyc_p\times\cyc_{p^a}$, where $p$ is an odd prime and $a\ge1$. The site maps have a prescribed common denominator, and the auxiliary tensor is returned entry by entry. Under splitting-denominator, concentrated-valuation and positive-deficit hypotheses, the minimum width is $p^a(p^2-p+1)$. The same lower bound holds separately for each auxiliary flattening rank, for every finite nonzero integer catalyst. A construction using $p-1$ free orbits and one orbit with stabilizer of order $p$ attains all three bounds. At equality, a $p$-step heavy circuit forces that stabilizer to have a cyclic complement; the rational common center is $E^{\times(p-1)}\times E^J$, with $E^J/\Q$ cyclic of degree $p^a$. We also give a general construction from a regular product of two cyclic groups. For the compositum of the cyclic cubic fields defined by $x^3+x^2-2x-1$ and $x^3-3x+1$, an explicit task has minimum width $\mu(63\cdot307^8)=21$.}
{本文确定一类整数张量精确转换的最小辅助维数。相应伽罗华扩张的群为 $\cyc_p\times\cyc_{p^a}$，其中 $p$ 为奇素数且 $a\ge1$。三站映射具有指定的公共分母，辅助张量必须逐系数原样归还。在分裂分母、集中赋值及正缺口条件下，最小宽度为 $p^a(p^2-p+1)$。对任意有限非零整数催化剂，该下界分别约束每站的辅助展平秩。由 $p-1$ 个自由轨道和一个稳定子阶为 $p$ 的轨道构成的见证同时达到三站下界。取等时，一个 $p$ 步重边圈迫使该稳定子具有循环补子群；有理共同中心为 $E^{\times(p-1)}\times E^J$，其中 $E^J/\Q$ 是 $p^a$ 次循环扩张。本文还给出由两个循环群的正则直积得到的一般构造。对于多项式 $x^3+x^2-2x-1$ 与 $x^3-3x+1$ 所定义的两个循环三次域的合成域，一个明确任务的最小宽度为 $\mu(63\cdot307^8)=21$。}
\par\medskip
\noindent\textbf{\tr{Keywords}{关键词}}\quad
\tr{Arithmetic Tensor Geometry; exact catalysis; Galois orbits; equivariant matching; catalyst width; finite separable commutative algebras.}
{算术张量几何；精确催化；伽罗华轨道；等变匹配；催化宽度；有限可分交换代数。}
\par\endgroup

\section{\tr{Introduction}{引言}}\label{sec:introduction}
\tr{A degree-nine multiplication table can require an auxiliary space of dimension twenty-one at each of its three sites. The denominator is essential to this assertion. Over $\Q$, the source and target below are equivalent by separate corrections on their output blocks. With restricted denominators, an auxiliary integer tensor can make the conversion possible, but it must be returned in its original coordinates. We show that the least auxiliary dimension is then governed by the orbit structure of the Galois group.}
{一个九次数域的乘法表可以在三个站点中的每站都需要二十一维辅助空间。分母限制是这一结论的关键。在 $\Q$ 上，下文的源张量和目标张量可以分别修正各输出块而得到等价。限制分母之后，辅助整数张量可以使转换成为可能，但它必须在原坐标中归还。本文证明，此时最小辅助维数受伽罗华群的轨道结构控制。}
\subsection{\tr{The exact model}{精确模型}}
\tr{We use the one-copy convention of Liu and Liu \cite[\S1.1]{P0}. Each of the three sites is a finite free integer module with a fixed basis. The product $\bt$ groups corresponding sites, and a direct sum splits all three sites simultaneously. For $D\in\Z_{>0}$ a witness consists of a nonzero integer tensor $K$ of format $n_1\times n_2\times n_3$ and three square integer matrices satisfying}
{本文采用 Liu 与 Liu \cite[\S1.1]{P0} 的单份转换约定。三个站点均为带固定基的有限自由整数模。乘积 $\bt$ 将对应站点配对，直和同时分解三个站点。对于 $D\in\Z_{>0}$，见证由格式为 $n_1\times n_2\times n_3$ 的非零整数张量 $K$ 和三个整数方阵组成，满足}
\begin{equation}\label{eq:exact}
 (F_1\otimes F_2\otimes F_3)(X\bt K)=D^3(Y\bt K).
\end{equation}
\tr{The matrices may mix original and auxiliary indices and need not be invertible or unimodular. The rational operations are $F_i/D$, so their denominators divide $D$. The same $K$ occurs on both sides, entry by entry. The width is $\max_i n_i$; its least possible value is $\mu(D)$, with value $+\infty$ if no witness exists. Write $s_i(K)$ for the rational flattening rank at site $i$. Thus $s_i(K)\le n_i$. We bound each $s_i(K)$ separately.}
{矩阵允许混合原指标与辅助指标，不要求可逆或幺模。有理操作为 $F_i/D$，其分母均整除 $D$。两边出现逐系数相同的 $K$。宽度是 $\max_i n_i$，最小可能值记为 $\mu(D)$；不存在见证时取 $+\infty$。记 $s_i(K)$ 为第 $i$ 站的有理展平秩，则 $s_i(K)\le n_i$。本文分别约束每个 $s_i(K)$。}
\tr{Let $R$ be an order in a degree-$d$ number field $E$, with fixed integer basis $b_1,\ldots,b_d$. Let $C_\gamma$ be the coefficient tensor of $(x,y)\mapsto\gamma xy$, and put $A=C_1$. For $0\ne\alpha\in R$ with positive ordinary norm $m=N_{E/\Q}(\alpha)$, consider}
{设 $R$ 为 $d$ 次数域 $E$ 的整序，固定整数基 $b_1,\ldots,b_d$。令 $C_\gamma$ 为 $(x,y)\mapsto\gamma xy$ 的系数张量，置 $A=C_1$。对普通范数 $m=N_{E/\Q}(\alpha)>0$ 的非零 $\alpha\in R$，考察}
\begin{equation}\label{eq:pair}
 X=A^{\oplus(d-1)}\oplus mA,\qquad Y=C_\alpha^{\oplus d}.
\end{equation}
\tr{Call $mA$ the heavy block and the others ordinary blocks. The cyclic group $\cyc_r$ is distinct from the weighted tensor $C_\gamma$. The coefficient action on a bilinear map $f$ is $(x,y)\mapsto F_3f(F_1^{\mathsf T}x,F_2^{\mathsf T}y)$.}
{称 $mA$ 为重块，其余为普通块。循环群 $\cyc_r$ 与加权张量 $C_\gamma$ 区分。系数作用对应的双线性映射为 $(x,y)\mapsto F_3f(F_1^{\mathsf T}x,F_2^{\mathsf T}y)$。}
\tr{Let $M$ be the normal closure, $G=\Gal(M/\Q)$ and $\om=\Hom_\Q(E,M)$. A splitting denominator is a positive integer $H$ for which the evaluation matrix $P=(\tau(b_j))_{\tau,j}$ satisfies}
{设 $M$ 为正规闭包，$G=\Gal(M/\Q)$，$\om=\Hom_\Q(E,M)$。若正整数 $H$ 使嵌入矩阵 $P=(\tau(b_j))_{\tau,j}$ 满足}
\begin{equation}\label{eq:splitting}
 HP^{-1}\in\operatorname{Mat}_d(\OO_M),
\end{equation}
\tr{Such an $H$ exists by trace duality. A prime $\ell$ is good if $\ell\nmid H$. At a prime ideal $\PP\mid\ell$, normalize $v_\PP(\ell)=1$. Concentration means that exactly one number in $(v_\PP(\tau\alpha))_{\tau\in\om}$ is positive. Their sum is $v_\ell(m)$, and changing $\PP$ permutes the list. Define}
{则称 $H$ 为分裂分母。迹对偶性保证这样的 $H$ 存在。称 $\ell\nmid H$ 的素数为好素数。在素理想 $\PP\mid\ell$ 处归一化 $v_\PP(\ell)=1$。集中性指 $(v_\PP(\tau\alpha))_{\tau\in\om}$ 恰有一个正值。这些数的和为 $v_\ell(m)$；改变 $\PP$ 只会置换该组数。定义}
\begin{equation}\label{eq:threshold}
 U=\prod_{\ell\mid m}\ell^{\left\lceil (d-1)v_\ell(m)/(3d)\right\rceil},
 \qquad\delta_\ell=v_\ell(m)-3v_\ell(D).
\end{equation}

\subsection{\tr{Results and their scope}{主要结果及范围}}
\begin{thm}[\tr{Prime-product width}{素数直积群的宽度}]\label{thm:main}
\tr{Suppose $E/\Q$ is Galois with $G\simeq\cyc_p\times\cyc_{p^a}$, where $p$ is an odd prime and $a\ge1$. Put $d=|G|=p^{a+1}$. Assume}
{设 $E/\Q$ 为伽罗华扩张，$G\simeq\cyc_p\times\cyc_{p^a}$，其中 $p$ 为奇素数且 $a\ge1$。置 $d=|G|=p^{a+1}$。假设}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=.1em]
\item $\gcd(m,H)=1$ \tr{and}{且} $HU\mid D$;
\item \tr{the valuations of $\alpha$ are concentrated at a good prime $\ell$}{在某个好素数 $\ell$ 处，$\alpha$ 的嵌入赋值集中};
\item $\delta_\ell>0$.
\end{enumerate}
\tr{Every witness then satisfies, separately for $i=1,2,3$,}
{则每个见证对于 $i=1,2,3$ 分别满足}
\begin{equation}\label{eq:lower-main}
 s_i(K)\ge L:=(p-1)|G|+\frac{|G|}{p}=p^a(p^2-p+1).
\end{equation}
\tr{There is an integer witness with all three ambient and effective auxiliary dimensions equal to $L$. Consequently,}
{存在三站环境辅助维数及有效辅助维数均等于 $L$ 的整数见证。因此，}
\begin{equation}\label{eq:width-main}
 \mu(D)=p^a(p^2-p+1).
\end{equation}
\end{thm}
\tr{The group prime $p$ and the valuation prime $\ell$ have different roles. This is a conditional theorem about the specified arithmetic task. A zero or negative deficit does not satisfy its lower-bound hypothesis. The case $p=2$ belongs to \cite[Theorem 3.6 and Proposition 4.2]{P0}.}
{群论素数 $p$ 与赋值素数 $\ell$ 的作用不同。这是针对指定算术任务的条件定理。零缺口或负缺口不满足其下界假设。$p=2$ 的情形已属于 \cite[定理 3.6、命题 4.2]{P0}。}
\tr{On the rational supports of $K$, its common center $\CC_\Q(K)$ consists of triples of endomorphisms whose actions at the separate sites give the same tensor. We recall the definition in Section~\ref{sec:matching}.}
{在 $K$ 的有理有效支撑上，共同中心 $\CC_\Q(K)$ 由三个端同态组成的三元组构成，要求其分别作用于各站时得到同一张量。第\ref{sec:matching}节将重述定义。}
\begin{thm}[\tr{The center at equality}{取等时的中心}]\label{thm:center}
\tr{Under the hypotheses of Theorem~\ref{thm:main}, suppose one effective dimension equals $L$. The primitive-state set over $E$ and the rational common center then have the form}
{在定理\ref{thm:main}的假设下，若某一站有效维数等于 $L$，则 $E$ 上的本原状态集与有理共同中心具有形式}
\begin{equation}\label{eq:center}
 S\simeq\coprod_{i=1}^{p-1}G\ \sqcup\ G/J,
 \qquad\CC_\Q(K)\simeq E^{\times(p-1)}\times E^J,
 \qquad |J|=p.
\end{equation}
\tr{There is $b\in G$ with $\ord(b)=p^a$ and $J\cap\langle b\rangle=1$. Hence $G=J\times\langle b\rangle$ and $E^J/\Q$ is cyclic of degree $p^a$. If all three effective dimensions equal $L$, then $K$ on its supports is rationally equivalent to the multiplication tensor of the product algebra in \eqref{eq:center}. Conversely, every order-$p$ subgroup having a cyclic complement occurs in a minimum-width witness constructed here.}
{存在 $b\in G$ 满足 $\ord(b)=p^a$ 且 $J\cap\langle b\rangle=1$。故 $G=J\times\langle b\rangle$，$E^J/\Q$ 为 $p^a$ 次循环扩张。若三站有效维数都等于 $L$，则 $K$ 在其支撑上有理等价于式\eqref{eq:center}所示直积代数的乘法张量。反之，每个具有循环补子群的 $p$ 阶子群，都可出现在本文构造的最小宽度见证中。}
\end{thm}
\tr{The assertion about $E^J$ requires the lifted heavy circuit at equality. For $a\ge2$ it fails for an arbitrary subgroup of order $p$. The theorem determines possible rational centers; it does not classify the integral lattices or integral isomorphism classes of all optimal catalysts.}
{关于 $E^J$ 的断言需要取等时重边圈的提升。对于 $a\ge2$，任意 $p$ 阶子群并不必然满足这一断言。本定理确定可能的有理中心，不分类全部最优催化剂的整数格或整同构类。}
\begin{cor}[\tr{A degree-nine task of width twenty-one}{宽度为二十一的九次任务}]\label{cor:nine}
\tr{Let $\theta_1,\theta_2$ be roots of $x^3+x^2-2x-1$ and $x^3-3x+1$, respectively. Set}
{令 $\theta_1,\theta_2$ 分别为 $x^3+x^2-2x-1$ 与 $x^3-3x+1$ 的根，并置}
\begin{equation}\label{eq:nine-data}
 \begin{gathered}
 E=\Q(\theta_1,\theta_2),\quad R=\Z[\theta_1,\theta_2],
 \quad\beta=\theta_1+\theta_2-2,\\
 \alpha=\beta^{27},\quad m=307^{27},\quad D=63\cdot307^8.
 \end{gathered}
\end{equation}
\tr{For \eqref{eq:pair}, one has}{对于式\eqref{eq:pair}中的张量对，有}
\begin{equation}\label{eq:nine-width}
 \mu(63\cdot307^8)=21.
\end{equation}
\end{cor}

\subsection{\tr{Relation to earlier work}{与已有工作的关系}}
\tr{The direct inputs are the simultaneous matching theorem and orbit-cycle lemma of \cite[Theorem 2.1 and Lemma 3.5]{P0}. That paper proves the free-orbit bound, identifies the order-two stabilizer mechanism behind the factor $3/2$, and constructs the corresponding regular-product witness \cite[Theorem 3.6 and Proposition 4.2]{P0}. Its Section 8 asks for further exact widths and already observes that stabilizer orders divide the embedding degree. The new assertions here are the odd-prime exact family, the full construction for a regular $\cyc_q\times\cyc_r$, and the forced cyclic complement and product center at equality.}
{直接数学前置是 \cite[定理 2.1、引理 3.5]{P0} 的同时匹配定理与轨道圈引理。该文证明自由轨道下界，识别 $3/2$ 倍率背后的二阶稳定子机制，并构造相应的正则直积群见证 \cite[定理 3.6、命题 4.2]{P0}。其第8节提出进一步的精确宽度问题，并已观察到稳定子阶整除嵌入次数。本文的新断言是奇素数精确族、正则 $\cyc_q\times\cyc_r$ 的完整构造，以及取等时被迫出现的循环补子群与直积中心。}
\tr{Liu and Liu \cite[Theorem 1.2]{P1} determine the width for a specified positive diagonal family by the least $k$ with $x^{ka}\in I^{nk}$, equivalently an integral-dependence degree. Both questions measure the cost of a point in a denominator spectrum. The present theorem retains the Galois action on field embeddings, and the formula of \cite{P1} is not applied to this task. The correspondence between finite separable commutative algebras and finite Galois sets is classical \cite[Lemma 58.2.2]{Stacks}; the content here is the particular Galois set forced by equality.}
{Liu 与 Liu \cite[定理 1.2]{P1} 对指定的正对角族证明：宽度等于使 $x^{ka}\in I^{nk}$ 成立的最小 $k$，亦即相应整依赖次数。两类问题均衡量分母谱中某一点的代价。本文保留数域嵌入上的伽罗华作用，并不将 \cite{P1} 的公式用于本任务。有限可分交换代数与有限伽罗华集之间的对应是经典理论 \cite[引理 58.2.2]{Stacks}；本文的内容在于取等时被迫出现的特定伽罗华集。}
\tr{The original ATG preprints \cite{OAI,Adelic} study geometric tensor functionals and simultaneous arithmetic comparisons, including approximation parameters. Their geometric factor $3/2$ for an equilateral triangle is a half-perimeter; the factor $3/2$ in \cite{P0} counts a free orbit and an orbit with a stabilizer of order two. This numerical coincidence is not used below. Standard facts on norms, ramification and trace-dual lattices are used as in \cite{Milne}.}
{最初的 ATG 预印本 \cite{OAI,Adelic} 研究几何张量泛函与同时算术比较，其中含有逼近参数。等边三角形的几何系数 $3/2$ 来自半周长；\cite{P0} 中的 $3/2$ 计数一个自由轨道与一个二阶稳定子的轨道。下文不使用这一数值巧合。范数、分歧及迹对偶格的标准事实采用 \cite{Milne} 中的形式。}

\section{\tr{One matching and an integral witness}{一个共同匹配与整数见证}}\label{sec:matching}
\tr{We record the parts of \cite[Section 2]{P0} used below, explaining both arbitrary-catalyst necessity and integer sufficiency. Here $E$ need not be Galois. Let $B$ index the $d$ outer blocks, with heavy block $s_*$. Put $x_{s_*}=m$ and $x_s=1$ otherwise.}
{本节列明下文调用的 \cite[第2节]{P0} 中的结论，说明任意催化剂的必要条件与整数充分性。这里不要求 $E$ 为伽罗华扩张。令 $B$ 标记 $d$ 个外块，重块为 $s_*$。置 $x_{s_*}=m$，其余 $x_s=1$。}
\begin{prop}[\tr{Matching input from P0}{P0 的匹配前置结果}]\label{prop:matching}
\tr{Every witness gives a nonempty finite $G$-set $S$, with $|S|\le s_i(K)$ for each $i$, and one $G$-equivariant permutation}
{每个见证给出非空有限 $G$ 集 $S$，对每个 $i$ 有 $|S|\le s_i(K)$，并给出一个共同的 $G$ 等变置换}
\begin{equation}\label{eq:permutation}
 \pi:B\times\om\times S\longrightarrow B\times\om\times S,
 \qquad(s,\tau,z)\longmapsto(t,\nu,z').
\end{equation}
\tr{At each finite prime $\PP\nmid H$ there are real potentials satisfying}
{在每个有限素位 $\PP\nmid H$ 处，存在实值势满足}
\begin{equation}\label{eq:necessary-potential}
 c_\PP(z')-c_\PP(z)\ge
 \ord_\PP(x_s)-\ord_\PP(\nu\alpha)-3\ord_\PP(D).
\end{equation}
\tr{Here $\ord_\PP$ is integer-valued, with $\ord_\PP(\ell)$ the ramification index. Conversely, assume $\gcd(m,H)=1$ and $H\mid D$. If one permutation admits nonnegative integer potentials satisfying \eqref{eq:necessary-potential} at every finite prime, with $c_{g\PP}(gz)=c_\PP(z)$ and zero potentials away from primes dividing $m$, it yields an integer witness with all three ambient and effective dimensions equal to $|S|$.}
{此处 $\ord_\PP$ 取整数值，$\ord_\PP(\ell)$ 为分歧指数。反之，假设 $\gcd(m,H)=1$ 且 $H\mid D$。若同一置换在每个有限素位都有满足\eqref{eq:necessary-potential}的非负整数势，且 $c_{g\PP}(gz)=c_\PP(z)$，在不整除 $m$ 的素位处为零，则它给出三站环境维数和有效维数均等于 $|S|$ 的整数见证。}
\end{prop}
\begin{proof}
\tr{Restrict $K$ to its supports $U_i$ and extend scalars to $M$. Its common center is}
{将 $K$ 限制到支撑 $U_i$，再将标量扩张到 $M$。其共同中心为}
\begin{equation}\label{eq:common-center-definition}
 \CC_M(K)=\{(a_1,a_2,a_3):a_i\in\End_M(U_i\otimes_\Q M),\
 a_1^{[1]}K=a_2^{[2]}K=a_3^{[3]}K\}.
\end{equation}
\tr{This algebra is commutative: move two central actions to distinct sites, commute them there, and use full support. Its primitive idempotents split all three supports simultaneously. Each primitive summand is nonzero at every site. Thus their set $S$ satisfies the three separate rank bounds. No reducedness or splitting of the center is assumed.}
{此代数交换：将两个中心作用移到不同站点，在那里交换，再利用满支撑即可。其本原幂等元同时分解三个支撑。每个本原分量在各站均非零，所以其集合 $S$ 满足三个独立的秩下界。此处不预设中心约化或已分裂。}
\tr{The splitting changes at the coefficient sites are $P^{-\mathsf T},P^{-\mathsf T},P$. Source and target supports have the same dimensions $d^2s_i(K)$. The witness maps restrict to isomorphisms, conjugating the common centers and permuting primitive summands. Rationality gives $G$-equivariance. This one permutation is independent of the prime. At a good prime the splitting changes and their inverses are integral. Taking the ambient matrix block from a projected primitive source to its matched target gives \eqref{eq:necessary-potential}, with $c_\PP(z)$ its minimum coefficient order. The primitive projections need not be integral; see \cite[Lemmas 2.2--2.3]{P0}.}
{三个系数站点的分裂变换为 $P^{-\mathsf T},P^{-\mathsf T},P$。源、目标支撑的维数同为 $d^2s_i(K)$，故见证映射在支撑上给出同构，共轭共同中心并置换本原分量。有理性保证 $G$ 等变。这个共同置换与素位无关。在好素数处，分裂变换及其逆均为整。将本原源分量投影后，取其至匹配目标的环境矩阵块，便得到\eqref{eq:necessary-potential}，其中 $c_\PP(z)$ 为其最小系数阶。本原投影本身不必为整；参见 \cite[引理 2.2--2.3]{P0}。}

\tr{For sufficiency form the product algebra, its maximal order, and the lattice}
{充分性方面，构造直积代数、其最大整序及格}
\begin{equation}\label{eq:state-algebra}
 \begin{gathered}
 A_S=(M^S)^G,\qquad O_S=(\OO_M^S)^G,\\
 \Lambda=\{u\in A_S:\ord_\PP(u_z)\ge-c_\PP(z)\text{ for all }\PP,z\}.
 \end{gathered}
\end{equation}
\tr{Invariant arrays satisfy $u_{gz}=g(u_z)$. Evaluation at orbit representatives identifies $A_S$ with a product of fields $M^{G_z}$, of total dimension $|S|$. The potentials have finite support, and $O_S\subseteq\Lambda\subseteq N^{-1}O_S$ for some positive integer $N$. Thus $\Lambda$ is a free lattice of rank $|S|$, stable under $O_S$. In integer bases take $K$ to be multiplication $O_S\times O_S\to\Lambda$. It is integral and has full rank at every site: over $\Q$ the lattices span $A_S$, and multiplication has a unit.}
{不变数组满足 $u_{gz}=g(u_z)$。在轨道代表处取值，将 $A_S$ 识别为固定域 $M^{G_z}$ 的直积，总维数为 $|S|$。势具有有限支撑，且对某个正整数 $N$ 有 $O_S\subseteq\Lambda\subseteq N^{-1}O_S$。故 $\Lambda$ 是秩为 $|S|$、在 $O_S$ 作用下稳定的自由格。在整数基中，取 $K$ 为乘法 $O_S\times O_S\to\Lambda$ 的张量。它是整数张量且每站满秩：在 $\Q$ 上各格生成 $A_S$，而乘法有单位元。}
\tr{For $L=O_S$ or $\Lambda$, let $\mathcal L_L$ be the lattice of equivariant arrays $t_{\tau,z}$ whose orders are at least $0$ or $-c_\PP(z)$, respectively. Evaluation gives an injection $\Phi_L:R\otimes_\Z L\to\mathcal L_L$ and}
{对 $L=O_S$ 或 $\Lambda$，令 $\mathcal L_L$ 为等变数组 $t_{\tau,z}$ 的格，其各处阶分别至少为 $0$ 或 $-c_\PP(z)$。嵌入取值给出单射 $\Phi_L:R\otimes_\Z L\to\mathcal L_L$，并有}
\begin{equation}\label{eq:sandwich}
 H\mathcal L_L\subseteq\Phi_L(R\otimes_\Z L)\subseteq\mathcal L_L.
\end{equation}
\tr{If $b^j$ is the trace-dual basis, the inverse coefficients of $Ht$ are $u_{j,z}=\sum_\tau H\tau(b^j)t_{\tau,z}$. They lie in $L$ by \eqref{eq:splitting}, and are equivariant. There is no division by stabilizer orders or orbit sizes.}
{若 $b^j$ 为迹对偶基，则 $Ht$ 的逆像系数为 $u_{j,z}=\sum_\tau H\tau(b^j)t_{\tau,z}$。由\eqref{eq:splitting}，它们属于 $L$ 且等变。这里不除以稳定子阶或轨道大小。}
\tr{Write $D=Hh$. For $i=(s,\tau,z)$ and $\pi i=(t,\nu,z')$, define}
{写成 $D=Hh$。对 $i=(s,\tau,z)$ 及 $\pi i=(t,\nu,z')$，定义}
\begin{equation}\label{eq:maps}
 r_i=h^3\frac{\nu\alpha}{x_s},\qquad
 (P_{\mathrm{in}}u)_i=Hu_{\pi i},\qquad
 (Q_{\mathrm{out}}v)_{\pi i}=Hr_iv_i.
\end{equation}
\tr{Both maps preserve equivariance. The potential inequalities give $\ord_\PP(r_i)\ge c_\PP(z)-c_\PP(z')$: over $m$, $H$ is a unit; elsewhere $x_s$ is a unit and the potentials vanish. The input and output maps therefore take the array lattices into their $H$ multiples. By \eqref{eq:sandwich}, they restrict to integer maps on the original lattices. Since $f_X(u,v)_i=x_su_iv_i$,}
{两映射均保持等变性。势不等式给出 $\ord_\PP(r_i)\ge c_\PP(z)-c_\PP(z')$：在 $m$ 上方 $H$ 是单位；其余素位的 $x_s$ 是单位且势为零。输入、输出映射因此把数组格映入其 $H$ 倍。由\eqref{eq:sandwich}，它们限制为原格上的整数映射。因为 $f_X(u,v)_i=x_su_iv_i$，所以}
\begin{equation}\label{eq:exact-coordinate}
 [Q_{\mathrm{out}}f_X(P_{\mathrm{in}}u,P_{\mathrm{in}}v)]_{\pi i}
 =H^3r_ix_su_{\pi i}v_{\pi i}
 =D^3(\nu\alpha)u_{\pi i}v_{\pi i}.
\end{equation}
\tr{Injectivity of evaluation returns the identity to the fixed integer bases. Transposing the input matrices gives \eqref{eq:exact}. The same catalyst is returned, without requiring any fractional ideal to be principal.}
{取值的单射性将恒等式带回固定整数基。转置输入矩阵即得\eqref{eq:exact}。同一催化剂原样归还，不要求任何分数理想为主理想。}
\end{proof}

\section{\tr{Orbit counting for the lower bound}{下界的轨道计数}}\label{sec:lower}
\tr{Now take $E=M$, so $G$ acts regularly on $\om$. Let $\ell$ be the concentrated good prime, $\tau_*$ the positive embedding, $e=v_\ell(m)$ and $\delta=\delta_\ell>0$. Every witness gives the finite state set of Proposition~\ref{prop:matching}. A heavy edge $z\to z'$ has target embedding $\lambda$. Translated valuation inequalities give vectors $R_z:\om\to\R$ such that}
{现在取 $E=M$，故 $G$ 在 $\om$ 上正则作用。设 $\ell$ 为集中好素数，$\tau_*$ 为正赋值嵌入，$e=v_\ell(m)$，$\delta=\delta_\ell>0$。每个见证给出命题\ref{prop:matching}中的有限状态集。重边 $z\to z'$ 的目标嵌入记为 $\lambda$。平移的赋值不等式给出向量 $R_z:\om\to\R$，使}
\begin{equation}\label{eq:heavy-rise}
 R_{gz}(\tau)=R_z(g^{-1}\tau),\qquad
 R_{z'}(\tau)-R_z(\tau)\ge\delta-e\one_{\tau=\lambda}.
\end{equation}
\tr{If $c(z)$ is the normalized minimum coefficient valuation at the chosen prime, take $R_z(\tau)$ to be the average of $c(gz)$ over $g\tau=\tau_*$. Here the average has one term. The heavy orbit graph has the $G$-orbits in $S$ as vertices and all heavy edges as directed edges. Every vertex has an outgoing edge.}
{若 $c(z)$ 为所选素位的归一化最小系数赋值，则取 $R_z(\tau)$ 为满足 $g\tau=\tau_*$ 的 $c(gz)$ 的平均；这里平均只有一项。重边轨道图以 $S$ 中的 $G$ 轨道为顶点，以所有重边为有向边。每个顶点都有出边。}
\begin{lem}[\tr{Ranked stabilizers on an orbit circuit}{轨道圈上排序的稳定子}]\label{lem:ranked}
\tr{A simple directed cycle of the heavy orbit graph has length $r\ge p$. Order its orbits by decreasing maximum of $R_z$, breaking ties arbitrarily. If $h_j$ is the stabilizer order in position $j$, then $h_j\le j$. Thus $h_1=\cdots=h_{p-1}=1$ and $h_p\le p$.}
{重边轨道图的简单有向圈长度满足 $r\ge p$。按 $R_z$ 的最大值递减排列圈上的轨道，平值可任意排序。若第 $j$ 位稳定子阶为 $h_j$，则 $h_j\le j$。因此 $h_1=\cdots=h_{p-1}=1$ 且 $h_p\le p$。}
\end{lem}
\begin{proof}
\tr{Every closed heavy walk uses every embedding label. Otherwise the coordinate of a missing label would increase strictly around the walk, contradicting \eqref{eq:heavy-rise}. Lift the orbit cycle to a path from $z$ to $bz$. Translate it by successive powers of $b$ to close the walk. The $\langle b\rangle$-orbits of its first $r$ labels therefore cover $\om$. In the regular action, $b$ has $|G|/\ord(b)$ cycles. Every element of $\cyc_p\times\cyc_{p^a}$ has order at most $p^a$, giving $r\ge p$.}
{每个闭重边游走必须使用所有嵌入标签，否则缺失标签的坐标将沿整个闭游走严格增加，与\eqref{eq:heavy-rise}矛盾。将轨道圈提升为从 $z$ 到 $bz$ 的路径，再按 $b$ 的连续幂平移而闭合。其最初 $r$ 个标签的 $\langle b\rangle$ 轨道因此覆盖 $\om$。在正则作用中，$b$ 有 $|G|/\ord(b)$ 条循环。$\cyc_p\times\cyc_{p^a}$ 中所有元素阶至多为 $p^a$，故 $r\ge p$。}
\tr{Let $t_z$ be the number of maximizing coordinates of $R_z$. After any $1\le k<t_z$ heavy steps, an originally maximizing coordinate has not yet served as a label, so its value has strictly increased. If $t_z>r$, taking $k=r$ contradicts return to the same orbit. Hence $t_z\le r$, and the next $t_z-1$ distinct cycle orbits have strictly larger maxima. This gives $t_j\le j$ in the chosen ordering. The stabilizer preserves the maximizing set and acts freely on it, since the embedding action is regular. Thus its order divides $t_j$, and $h_j\le j$. Each $h_j$ is a power of $p$, proving the last assertions.}
{令 $t_z$ 为 $R_z$ 取最大值的坐标个数。经过任意 $1\le k<t_z$ 个重边步骤后，总有一个原本取最大值的坐标尚未成为标签，其值严格增加。若 $t_z>r$，取 $k=r$ 即与返回同一轨道矛盾。因此 $t_z\le r$，且后续 $t_z-1$ 个不同的圈上轨道均有严格更大的最大值。按上述排序得到 $t_j\le j$。稳定子保持最大值坐标集，并在其上自由作用，因为嵌入作用正则。所以稳定子阶整除 $t_j$，并有 $h_j\le j$。每个 $h_j$ 均为 $p$ 的幂，最后的断言随之成立。}
\end{proof}
\tr{The lifting and ranking are the arguments of \cite[Lemma 3.5]{P0}; the sharpening uses the allowed stabilizer orders of this $p$-group. Orbit--stabilizer alone does not force the first $p-1$ orbits to be free.}
{提升与排序来自 \cite[引理 3.5]{P0}；本次加强使用该 $p$ 群允许的稳定子阶。仅凭轨道--稳定子公式，并不能迫使前 $p-1$ 个轨道自由。}
\begin{proof}[\tr{Proof of the lower bound in Theorem~\ref{thm:main}}{定理\ref{thm:main}下界的证明}]
\tr{A finite directed graph with an outgoing edge at each vertex has a simple directed cycle. Apply Lemma~\ref{lem:ranked} and sum its disjoint orbit sizes. With $n=|G|$,}
{每个顶点都有出边的有限有向图含有简单有向圈。应用引理\ref{lem:ranked}并对其中互不相交的轨道大小求和。记 $n=|G|$，则}
\begin{equation}\label{eq:orbit-count}
 |S|\ge\sum_{j=1}^r\frac{n}{h_j}\ge(p-1)n+\frac np=L.
\end{equation}
\tr{Proposition~\ref{prop:matching} gives $s_i(K)\ge|S|$ independently at each site. No restriction was placed on the coefficients of $K$ or the matrices beyond \eqref{eq:exact}.}
{命题\ref{prop:matching}分别在每站给出 $s_i(K)\ge|S|$。除\eqref{eq:exact}外，未对 $K$ 或见证矩阵的系数施加限制。}
\end{proof}

\section{\tr{A construction from a regular cyclic product}{正则循环直积群的构造}}\label{sec:upper}
\begin{thm}[\tr{Regular-product upper bound}{正则直积上界}]\label{thm:upper}
\tr{Let $E$ have degree $d$, normal closure $M$, and group $G$. Suppose $G$ contains a subgroup $\langle\sigma\rangle\times\langle b\rangle\simeq\cyc_q\times\cyc_r$ acting regularly on $\om$, where $q\ge2$, $r\ge1$, and $d=qr$. If $\gcd(m,H)=1$ and $HU\mid D$, there is an integer witness with all three ambient and effective dimensions equal to}
{设 $E$ 的次数为 $d$，正规闭包为 $M$，群为 $G$。假设 $G$ 含有在 $\om$ 上正则作用的子群 $\langle\sigma\rangle\times\langle b\rangle\simeq\cyc_q\times\cyc_r$，其中 $q\ge2$，$r\ge1$，$d=qr$。若 $\gcd(m,H)=1$ 且 $HU\mid D$，则存在三站环境维数和有效维数均等于下式的整数见证：}
\begin{equation}\label{eq:upper-size}
 (q-1)|G|+\frac{|G|}{q}.
\end{equation}
\tr{No concentration assumption is required.}{此处不要求赋值集中。}
\end{thm}
\tr{We prove the theorem by specifying the whole permutation in Proposition~\ref{prop:matching}. Fix $\tau_0\in\om$, put $J=\langle\sigma\rangle$, and take}
{通过给出命题\ref{prop:matching}中的完整置换来证明本定理。固定 $\tau_0\in\om$，置 $J=\langle\sigma\rangle$，取}
\begin{equation}\label{eq:states}
 S=\{X_{i,g}:1\le i<q,\ g\in G\}\ \sqcup\ \{Y_{gJ}:gJ\in G/J\}.
\end{equation}
\tr{The action is left multiplication on the group and coset coordinates. This gives the cardinality in \eqref{eq:upper-size}.}
{群作用为群坐标及陪集坐标上的左乘，状态数即为\eqref{eq:upper-size}。}
\subsection{\tr{Nonnegative vector potentials}{非负向量势}}
\tr{Every embedding is uniquely $\sigma^\varepsilon b^j\tau_0$, where $0\le\varepsilon<q$ and $0\le j<r$. Define}
{每个嵌入唯一表示为 $\sigma^\varepsilon b^j\tau_0$，其中 $0\le\varepsilon<q$ 且 $0\le j<r$。定义}
\begin{equation}\label{eq:vector-potential}
 \begin{aligned}
 R_Y(\sigma^\varepsilon b^j\tau_0)&=d-1-qj,\\
 R_{X_i}&=R_Y+i\one-d\sum_{\varepsilon=0}^{i-1}e_{\sigma^\varepsilon\tau_0}.
 \end{aligned}
\end{equation}
\tr{Extend by $R_{gz}(\tau)=R_z(g^{-1}\tau)$. Since $R_Y$ is $J$-invariant, this is well-defined on cosets. All coordinates are nonnegative integers. A decreased coordinate has value $i-1$; every other coordinate is at least $q-1$. Direct subtraction gives}
{按 $R_{gz}(\tau)=R_z(g^{-1}\tau)$ 延拓。由于 $R_Y$ 在 $J$ 下不变，陪集上的定义良好。各坐标均为非负整数：被减小的坐标等于 $i-1$，其余坐标至少为 $q-1$。直接相减得到}
\begin{equation}\label{eq:vector-differences}
 \begin{aligned}
 R_{X_1}-R_Y&=\one-de_{\tau_0},\\
 R_{X_{i+1}}-R_{X_i}&=\one-de_{\sigma^i\tau_0}\quad(1\le i<q-1),\\
 bR_Y-R_{X_{q-1}}&=\one-de_{\sigma^{q-1}\tau_0}.
 \end{aligned}
\end{equation}
\subsection{\tr{The full permutation}{完整置换}}
\tr{Index outer blocks by $B=(\Z/q\Z)\times(\Z/r\Z)$, with $s_*=(0,-1)$. Define the bijection $\phi_i:B\to\om$ by}
{以 $B=(\Z/q\Z)\times(\Z/r\Z)$ 标记外块，重块为 $s_*=(0,-1)$。定义双射 $\phi_i:B\to\om$：}
\begin{equation}\label{eq:phi}
 \phi_i(\varepsilon,k)=\sigma^{\varepsilon+i-1}b^{k+1}\tau_0.
\end{equation}
\tr{At a free state, write the source embedding uniquely as $g\phi_i(t)$ and set}
{在自由状态处，将源嵌入唯一写成 $g\phi_i(t)$，并置}
\begin{equation}\label{eq:pi-free}
 \pi(s,g\phi_i(t),X_{i,g})=
 \begin{cases}
 (t,g\phi_i(s),X_{i,g}),&s\ne s_*,\\
 (t,g\sigma^i\tau_0,X_{i+1,g}),&s=s_*,\ i<q-1,\\
 (t,g\sigma^{q-1}\tau_0,Y_{gbJ}),&s=s_*,\ i=q-1.
 \end{cases}
\end{equation}
\tr{At $Y_{gJ}$, write the source embedding uniquely as $ub^j\tau_0$, with $u\in gJ$ and $0\le j<r$. Set}
{在 $Y_{gJ}$ 处，将源嵌入唯一写成 $ub^j\tau_0$，其中 $u\in gJ$，$0\le j<r$。置}
\begin{equation}\label{eq:pi-quotient}
 \pi((\varepsilon,k),ub^j\tau_0,Y_{gJ})=
 \begin{cases}
 ((\varepsilon,j),u\tau_0,X_{1,u}),&k=-1,\\
 ((\varepsilon,j),ub^k\tau_0,Y_{gJ}),&k\ne-1.
 \end{cases}
\end{equation}
\tr{All $q$ blocks with $k=-1$ leave the quotient orbit. Only the block with $\varepsilon=0$ is heavy; the other $q-1$ are ordinary. Their transfer is needed for bijectivity.}
{所有 $k=-1$ 的 $q$ 个块都会离开商轨道。其中只有 $\varepsilon=0$ 的块是重块，其余 $q-1$ 个为普通块。双射性需要这些普通块同时转移。}

\begin{lem}[\tr{Bijectivity and equivariance}{双射性与等变性}]\label{lem:permutation}
\tr{Equations \eqref{eq:pi-free}--\eqref{eq:pi-quotient} define a $G$-equivariant permutation of $B\times\om\times S$.}
{式\eqref{eq:pi-free}--\eqref{eq:pi-quotient}定义 $B\times\om\times S$ 上的 $G$ 等变置换。}
\end{lem}
\begin{proof}
\tr{Fix a target free state $X_{i,g}$ and a target block $t$. Its ordinary self-edges fill each embedding other than $g\sigma^{i-1}\tau_0$ exactly once, since the excluded source block is $s_*$ and $\phi_i(s_*)=\sigma^{i-1}\tau_0$. If $i>1$, the missing position has the unique preimage $(s_*,g\phi_{i-1}(t),X_{i-1,g})$. If $i=1$ and $t=(\varepsilon,j)$, its unique preimage is $((\varepsilon,-1),gb^j\tau_0,Y_{gJ})$.}
{固定目标自由状态 $X_{i,g}$ 和目标外块 $t$。普通自环恰好各填入一次除 $g\sigma^{i-1}\tau_0$ 以外的所有嵌入，因为被排除的源块为 $s_*$，且 $\phi_i(s_*)=\sigma^{i-1}\tau_0$。若 $i>1$，缺失位置的唯一原像为 $(s_*,g\phi_{i-1}(t),X_{i-1,g})$。若 $i=1$ 且 $t=(\varepsilon,j)$，唯一原像为 $((\varepsilon,-1),gb^j\tau_0,Y_{gJ})$。}
\tr{Fix a target quotient state $Y_{gJ}$ and target block. If $t=(\varepsilon,j)$ and $\nu=ub^k\tau_0$ with $u\in gJ$ and $k\ne-1$, its unique ordinary preimage is $((\varepsilon,k),ub^j\tau_0,Y_{gJ})$. Thus its self-edges fill precisely the embeddings outside $\{ub^{-1}\tau_0:u\in gJ\}$. For each missing embedding $\nu$ there is a unique $h\in gb^{-1}J$ with $h\sigma^{q-1}\tau_0=\nu$. Indeed, $b$ commutes with $J$ and $J$ acts freely on the embeddings. The unique preimage is $(s_*,h\phi_{q-1}(t),X_{q-1,h})$. This proves existence and uniqueness of a preimage at every target, hence bijectivity in both directions.}
{固定目标商状态 $Y_{gJ}$ 及目标外块。若 $t=(\varepsilon,j)$ 且 $\nu=ub^k\tau_0$，其中 $u\in gJ$、$k\ne-1$，则其唯一普通原像为 $((\varepsilon,k),ub^j\tau_0,Y_{gJ})$。所以其自环恰好填满 $\{ub^{-1}\tau_0:u\in gJ\}$ 以外的嵌入。对每个缺失嵌入 $\nu$，存在唯一 $h\in gb^{-1}J$ 使 $h\sigma^{q-1}\tau_0=\nu$，因为 $b$ 与 $J$ 交换且 $J$ 在嵌入上自由作用。唯一原像为 $(s_*,h\phi_{q-1}(t),X_{q-1,h})$。每个目标都有唯一原像，故两个方向的双射性成立。}
\tr{The quotient rule uses the actual element $u$ in the coset, uniquely recovered from the source embedding, and is therefore independent of a coset representative. Left multiplication by $h\in G$ replaces $g,u$ by $hg,hu$, without changing any finite index. Both formulas consequently commute with $G$.}
{商轨道规则使用陪集中由源嵌入唯一恢复的实际元素 $u$，因而不依赖陪集代表。左乘 $h\in G$ 只把 $g,u$ 替换为 $hg,hu$，不改变有限指标，所以两个公式都与 $G$ 作用交换。}
\end{proof}
\subsection{\tr{All finite places at once}{同时处理所有有限素位}}
\tr{For a finite prime $\PP$ of $M$, put $E_\PP=\ord_\PP(m)$, $\rho_\PP=\ord_\PP(D)$ and}
{对 $M$ 的有限素位 $\PP$，置 $E_\PP=\ord_\PP(m)$，$\rho_\PP=\ord_\PP(D)$，并定义}
\begin{equation}\label{eq:local-potential}
 Q_\PP(z)=\frac1d\sum_{\tau\in\om}R_z(\tau)\ord_\PP(\tau\alpha),
 \qquad c_\PP(z)=\lfloor Q_\PP(z)\rfloor.
\end{equation}
\tr{All these potentials use the same permutation. Each non-self edge with target embedding $\lambda$, including each extra ordinary transfer, satisfies $R_{z'}-R_z=\one-de_\lambda$ by \eqref{eq:vector-differences}. Hence}
{所有这些势使用同一置换。每条非自环边，包括每条额外普通块转移，若目标嵌入为 $\lambda$，则由\eqref{eq:vector-differences}有 $R_{z'}-R_z=\one-de_\lambda$。故}
\begin{equation}\label{eq:local-difference}
 Q_\PP(z')-Q_\PP(z)=E_\PP/d-\ord_\PP(\lambda\alpha).
\end{equation}
\tr{The condition $U\mid D$ implies $3d\rho_\PP\ge(d-1)E_\PP$, after multiplying rational-prime orders by the ramification index. Thus \eqref{eq:local-difference} is at least $E_\PP-\ord_\PP(\lambda\alpha)-3\rho_\PP$, the required heavy-edge weight. An ordinary transfer has the weaker weight $-\ord_\PP(\lambda\alpha)-3\rho_\PP$. An ordinary self-edge has zero potential difference and nonpositive weight.}
{条件 $U\mid D$ 将有理素数处的阶乘以分歧指数后给出 $3d\rho_\PP\ge(d-1)E_\PP$。因此\eqref{eq:local-difference}至少为 $E_\PP-\ord_\PP(\lambda\alpha)-3\rho_\PP$，即所需重边权。普通跨层边的权更弱，为 $-\ord_\PP(\lambda\alpha)-3\rho_\PP$。普通自环的势差为零，而边权非正。}
\tr{Every edge weight $w$ is an integer. From $Q_\PP(z')\ge Q_\PP(z)+w$ one obtains $\lfloor Q_\PP(z')\rfloor\ge\lfloor Q_\PP(z)\rfloor+w$. Thus rounding preserves every inequality. Nonnegativity follows from \eqref{eq:vector-potential}; equivariance follows by reindexing the embeddings, and outside $m$ all potentials vanish. Proposition~\ref{prop:matching} now supplies an integer witness of size \eqref{eq:upper-size}, proving Theorem~\ref{thm:upper}.}
{所有边权 $w$ 都是整数。由 $Q_\PP(z')\ge Q_\PP(z)+w$ 可得 $\lfloor Q_\PP(z')\rfloor\ge\lfloor Q_\PP(z)\rfloor+w$，所以取整保持全部不等式。非负性来自\eqref{eq:vector-potential}；对嵌入重编号即得等变性；在 $m$ 以外的素位处所有势为零。命题\ref{prop:matching}于是给出大小为\eqref{eq:upper-size}的整数见证，证明了定理\ref{thm:upper}。}
\begin{proof}[\tr{Completion of Theorem~\ref{thm:main}}{定理\ref{thm:main}的证明完成}]
\tr{Take $q=p$, $r=p^a$, and the regular product equal to $G$. Theorem~\ref{thm:upper} attains $L$ at all three sites. Combine this with \eqref{eq:orbit-count}.}
{取 $q=p$，$r=p^a$，正则直积子群即为 $G$。定理\ref{thm:upper}在三站同时达到 $L$。结合\eqref{eq:orbit-count}即得结论。}
\end{proof}

\section{\tr{Equality, cyclic complements and the common center}{取等、循环补子群与共同中心}}\label{sec:center}
\begin{proof}[\tr{Proof of Theorem~\ref{thm:center}}{定理\ref{thm:center}的证明}]
\tr{Suppose $s_i(K)=L$ at one site. Proposition~\ref{prop:matching} and \eqref{eq:orbit-count} give $|S|=L$. The simple orbit cycle has exactly $p$ vertices: the first $p$ already contribute at least $L$, so a further orbit would make the bound strict. Every term is an equality. Its first $p-1$ ranked stabilizers are trivial, the last has order $p$, and these orbits exhaust $S$. This proves the state decomposition in \eqref{eq:center}.}
{设某站 $s_i(K)=L$。命题\ref{prop:matching}与\eqref{eq:orbit-count}给出 $|S|=L$。简单轨道圈恰有 $p$ 个顶点：前 $p$ 个已贡献至少 $L$，再有轨道会使下界严格。每项均取等，所以排序后的前 $p-1$ 个稳定子平凡，最后一个阶为 $p$，且这些轨道耗尽 $S$。式\eqref{eq:center}的状态分解得证。}
\tr{Choose a state $y$ with stabilizer $J$ of order $p$. Lift the $p$-step orbit cycle starting at $y$, with endpoint $by$ and labels $\lambda_1,\ldots,\lambda_p$. Summing \eqref{eq:heavy-rise} gives}
{选择稳定子为 $p$ 阶子群 $J$ 的状态 $y$。从 $y$ 提升 $p$ 步轨道圈，终点记为 $by$，标签记为 $\lambda_1,\ldots,\lambda_p$。对\eqref{eq:heavy-rise}求和得}
\begin{equation}\label{eq:p-step}
 R_y(b^{-1}\tau)-R_y(\tau)
 \ge p\delta-e\sum_{j=1}^p\one_{\tau=\lambda_j}.
\end{equation}
\tr{Sum over a cycle of $b$ on $\om$. Without a label its left side would be zero and its right side positive. Every $b$-cycle thus contains a label. There are at least $p$ cycles, because $\ord(b)\le p^a$, and only $p$ labels counted with multiplicity. Consequently there are exactly $p$ cycles, $\ord(b)=p^a$, and each cycle contains exactly one label.}
{沿 $b$ 在 $\om$ 上的一条循环求和。若不含标签，左边为零而右边为正。因此每条 $b$ 循环均含标签。由 $\ord(b)\le p^a$，循环至少有 $p$ 条，而计重标签总共只有 $p$ 个。故恰有 $p$ 条循环，$\ord(b)=p^a$，每条循环恰含一个标签。}
\tr{On a cycle with exceptional label $\lambda$, every other step of \eqref{eq:p-step} strictly increases the potential. In the order $b^{-1}\lambda,b^{-2}\lambda,\ldots,b^{-p^a}\lambda=\lambda$, the values of $R_y$ strictly increase and are therefore distinct. If $h\in J\cap\langle b\rangle$, then $hy=y$ implies $R_y(h^{-1}\tau)=R_y(\tau)$. These embeddings lie in the same $b$-cycle, so distinctness forces $h^{-1}\tau=\tau$. Regularity gives $h=1$. Hence}
{在例外标签为 $\lambda$ 的循环上，\eqref{eq:p-step}的其余步骤均使势严格增加。按 $b^{-1}\lambda,b^{-2}\lambda,\ldots,b^{-p^a}\lambda=\lambda$ 的顺序，$R_y$ 的值严格增加，因而互异。若 $h\in J\cap\langle b\rangle$，则 $hy=y$ 给出 $R_y(h^{-1}\tau)=R_y(\tau)$。这两个嵌入在同一 $b$ 循环内，故互异性迫使 $h^{-1}\tau=\tau$。正则性给出 $h=1$。因此}
\begin{equation}\label{eq:complement}
 \ord(b)=p^a,\qquad J\cap\langle b\rangle=1,
 \qquad G=J\times\langle b\rangle.
\end{equation}
\tr{The last equality follows since the subgroups commute and their orders multiply to $|G|$. Galois correspondence now gives $\Gal(E^J/\Q)\simeq G/J\simeq\cyc_{p^a}$.}
{最后一个等式来自子群彼此交换且其阶的乘积为 $|G|$。伽罗华对应于是给出 $\Gal(E^J/\Q)\simeq G/J\simeq\cyc_{p^a}$。}
\tr{At the site of dimension $|S|$, every primitive support is a line. The common center acts faithfully there, preserves these lines, and contains every primitive coordinate projection. It is therefore exactly $E^S$. This excludes any radical or further residue extension without assuming their absence beforehand. The center is defined by rational linear equations, so}
{在维数为 $|S|$ 的站点，每个本原支撑均为一条直线。共同中心在此忠实作用，保持这些直线，并包含所有本原坐标投影。因此它恰为 $E^S$。这排除了根基或进一步的剩余域扩张，而未在此前预设其不存在。中心由有理线性方程定义，所以}
\begin{equation}\label{eq:center-descent}
 \CC_\Q(K)\simeq(E^S)^G\simeq E^{\times(p-1)}\times E^J.
\end{equation}
\tr{For one orbit $G/J$, descent evaluates an invariant array at $J$. The inverse sends $v\in E^J$ to $(gJ\mapsto g(v))$, which is well-defined. This is the finite separable commutative algebra correspondence \cite{Stacks}.}
{对轨道 $G/J$，下降是在 $J$ 处对不变数组取值。逆映射把 $v\in E^J$ 送到 $(gJ\mapsto g(v))$，且定义良好。这就是有限可分交换代数对应 \cite{Stacks}。}
\tr{Suppose all three effective dimensions are $L$, and denote the product algebra in \eqref{eq:center-descent} by $A_S$. Each support, or its dual with the transpose action, is a faithful $A_S$-module. Every field factor occurs, and the total rational dimension is $\dim_\Q A_S$. Each module is therefore free of rank one over $A_S$. In $A_S$-bases, balancing over the center writes the trilinear form as $\lambda(xyz)$. The nondegenerate trace pairing gives $\lambda(t)=\Tr_{A_S/\Q}(\xi t)$. Full support makes every component of $\xi$ nonzero, so $\xi$ is a unit. Absorb it at one site and identify the output dual by the trace pairing to obtain the multiplication tensor.}
{设三个有效维数均为 $L$，并将\eqref{eq:center-descent}中的直积代数记为 $A_S$。每个支撑，或带转置作用的对偶支撑，都是忠实 $A_S$ 模。每个域因子都出现，而总有理维数为 $\dim_\Q A_S$，故每个模在 $A_S$ 上均为秩一自由模。在 $A_S$ 基中，中心的平衡性将三线性形式写成 $\lambda(xyz)$。迹配对非退化，给出 $\lambda(t)=\Tr_{A_S/\Q}(\xi t)$。满支撑使 $\xi$ 的每个分量非零，故 $\xi$ 为单位。将其吸收到一站，并用迹配对识别输出对偶，即得乘法张量。}
\tr{Conversely, if $J$ has a cyclic complement, choose a generator of $J$ as $\sigma$ and a complement generator as $b$ in Theorem~\ref{thm:upper}. The resulting catalyst has rational multiplication algebra $E^{\times(p-1)}\times E^J$. The center of the multiplication tensor of a unital commutative algebra is that algebra: a central map is multiplication by its value at $1$ in the balanced bilinear convention. This proves the converse assertion.}
{反之，若 $J$ 具有循环补子群，则在定理\ref{thm:upper}中取 $J$ 的生成元为 $\sigma$，补子群生成元为 $b$。所得催化剂的有理乘法代数为 $E^{\times(p-1)}\times E^J$。带单位交换代数的乘法张量的中心就是该代数：在平衡双线性约定中，中心映射是乘以其在 $1$ 处的值。因此反向断言成立。}
\end{proof}
\begin{rem}\label{rem:equality-scope}
\tr{For $a\ge2$, the order-$p$ subgroup inside the long cyclic factor has quotient $\cyc_p\times\cyc_{p^{a-1}}$, which is not cyclic. Also one-site equality need not imply three-site equality: tensor a minimum catalyst with $\sum_{j=1}^t1\otimes e_j\otimes e_j$. This gives another witness with effective dimensions $L,tL,tL$. The rational equivalence above makes no integral unimodular classification.}
{当 $a\ge2$ 时，长循环因子内的 $p$ 阶子群给出的商为 $\cyc_p\times\cyc_{p^{a-1}}$，并不循环。此外，一站取等不推出三站取等：将最小催化剂与 $\sum_{j=1}^t1\otimes e_j\otimes e_j$ 作逐站张量积，就得到有效维数为 $L,tL,tL$ 的另一见证。上述有理等价不作整幺模分类。}
\end{rem}

\section{\tr{The degree-nine example}{九次实例}}\label{sec:example}
\tr{We prove Corollary~\ref{cor:nine} using exact computations that are also reproducible in the companion certificate. Put}
{以下用精确计算证明推论\ref{cor:nine}，配套证书可独立复现这些计算。置}
\begin{equation}\label{eq:cubics}
 f_1(x)=x^3+x^2-2x-1,\qquad f_2(x)=x^3-3x+1.
\end{equation}
\subsection{\tr{The field and its group}{数域及其群}}
\tr{Neither cubic has a rational root: their only possible integer roots are $1$ and $-1$, and neither is a root. Their discriminants are $49$ and $81$. An irreducible cubic with square discriminant has Galois group $\cyc_3$, so $E_i=\Q(\theta_i)$ is cyclic cubic. The first field ramifies at $7$, since}
{两个三次多项式均无有理根：可能的整数根只有 $1$ 与 $-1$，而两者均非根。它们的判别式分别为 $49$ 与 $81$。不可约三次多项式若判别式为平方，其伽罗华群即为 $\cyc_3$，故 $E_i=\Q(\theta_i)$ 为循环三次域。第一个域在 $7$ 处分歧，因为}
\begin{equation}\label{eq:eisenstein}
 f_1(x+2)=x^3+7x^2+14x+7
\end{equation}
\tr{is $7$-Eisenstein. The second is unramified at $7$, since $7\nmid81$. The fields are distinct; their intersection, having degree dividing three, is $\Q$. Thus}
{满足 $7$-Eisenstein 判据。第二个域在 $7$ 处不分歧，因为 $7\nmid81$。两域不同；交域的次数整除三，故交域为 $\Q$。因此}
\begin{equation}\label{eq:field-group}
 [E:\Q]=9,\qquad \Gal(E/\Q)\simeq\cyc_3\times\cyc_3.
\end{equation}
\tr{The nine products $\theta_1^i\theta_2^j$, $0\le i,j\le2$, form an integer basis of $R$ and a rational basis of $E$. No maximal-order assumption is needed.}
{九个乘积 $\theta_1^i\theta_2^j$（$0\le i,j\le2$）构成 $R$ 的整数基及 $E$ 的有理基。这里不需要最大整序假设。}
\subsection{\tr{Norm and trace-dual denominators}{范数与迹对偶分母}}
\tr{For $\beta=\theta_1+\theta_2-2$, take the norm first over $E_1$ and reduce modulo $f_1$. This gives}
{对于 $\beta=\theta_1+\theta_2-2$，先对 $E/E_1$ 取范数，再模 $f_1$ 约化，得}
\begin{equation}\label{eq:relative-norm}
 N_{E/E_1}(\beta)=-f_2(2-\theta_1)=-7\theta_1^2+11\theta_1-2.
\end{equation}
\tr{Multiplication by this element on $1,\theta_1,\theta_1^2$ has matrix}
{此元素在基 $1,\theta_1,\theta_1^2$ 上的乘法矩阵为}
\begin{equation}\label{eq:norm-matrix}
 M_u=\begin{pmatrix}-2&-7&18\\11&-16&29\\-7&18&-34\end{pmatrix},
 \qquad \det M_u=307.
\end{equation}
\tr{Hence $N_{E/\Q}(\beta)=307$. Directly computing the determinant of the degree-nine multiplication matrix gives the same value.}
{故 $N_{E/\Q}(\beta)=307$。直接计算九阶乘法矩阵的行列式亦得到相同值。}
\tr{The two power-basis trace matrices and their inverses are}
{两个幂基的迹矩阵及其逆为}
\begin{equation}\label{eq:trace-matrices}
 T_1=\begin{pmatrix}3&-1&5\\-1&5&-4\\5&-4&13\end{pmatrix},
 \qquad T_2=\begin{pmatrix}3&0&6\\0&6&-3\\6&-3&18\end{pmatrix},
\end{equation}
\begin{equation}\label{eq:trace-inverses}
 T_1^{-1}=\frac17\begin{pmatrix}7&-1&-3\\-1&2&1\\-3&1&2\end{pmatrix},
 \quad T_2^{-1}=\frac19\begin{pmatrix}11&-2&-4\\-2&2&1\\-4&1&2\end{pmatrix}.
\end{equation}
\tr{The trace matrix of the product basis is $T_1\otimes T_2$. Its inverse has denominator dividing $63$. Therefore $63$ times every trace-dual basis element belongs to $R$. Since $(P^{-1})_{j\tau}=\tau(b^j)$, this proves that $H=63$ is a legal splitting denominator. No minimality claim is needed.}
{乘积基的迹矩阵为 $T_1\otimes T_2$，其逆矩阵的分母整除 $63$。因此每个迹对偶基元素乘以 $63$ 后都属于 $R$。由 $(P^{-1})_{j\tau}=\tau(b^j)$ 可知，$H=63$ 是合法分裂分母；不需要断言它最小。}
\subsection{\tr{The concentrated prime and the width}{集中素数与宽度}}
\tr{Trial division by primes at most $17$ proves that $307$ is prime. It does not divide $H$. Modulo $307$, the root sets are}
{对不超过 $17$ 的素数试除可知 $307$ 为素数，且不整除 $H$。模 $307$ 的根集为}
\begin{equation}\label{eq:roots}
 f_1:\{63,267,283\},\qquad f_2:\{26,60,221\}.
\end{equation}
\tr{All roots are distinct. The only pair with $\theta_1+\theta_2-2=0$ in the residue field is $(283,26)$. Alternatively, the principal ideal $(\beta)$ in $\OO_E$ has norm $307$, so it is a prime ideal of residue degree one. Since $307$ is unramified and $E/\Q$ is Galois, all primes over it have ramification index and residue degree one; it splits completely. The ideal norm shows that the unique nonzero order of $\beta$ is exactly one. Its conjugates therefore have concentrated valuations at each of the nine primes.}
{所有根互异。使剩余域中的 $\theta_1+\theta_2-2=0$ 成立的唯一根对为 $(283,26)$。也可从理想范数看出：$\OO_E$ 中的主理想 $(\beta)$ 范数为 $307$，所以它是剩余次数为一的素理想。由于 $307$ 不分歧且 $E/\Q$ 伽罗华，所有上方素理想的分歧指数和剩余次数均为一，故完全分裂。理想范数又说明 $\beta$ 唯一非零的阶恰为一。因此，在九个素位中的每个位置，其共轭赋值均集中。}
\tr{With the parameters in \eqref{eq:nine-data}, one obtains}
{采用\eqref{eq:nine-data}中的参数，得到}
\begin{equation}\label{eq:nine-budget}
 U=307^{\lceil 8\cdot27/27\rceil}=307^8,
 \qquad D=HU,\qquad \delta_{307}=27-3\cdot8=3>0.
\end{equation}
\tr{Also $\gcd(m,H)=1$. Theorem~\ref{thm:main}, with group prime $p=3$ and valuation prime $\ell=307$, gives $\mu(D)=2\cdot9+3=21$. This proves Corollary~\ref{cor:nine}.}
{还有 $\gcd(m,H)=1$。在定理\ref{thm:main}中取群论素数 $p=3$、赋值素数 $\ell=307$，即得 $\mu(D)=2\cdot9+3=21$，从而证明推论\ref{cor:nine}。}
\subsection{\tr{An explicit integer catalyst}{一个明确的整数催化剂}}
\tr{Choose commuting generators by}
{选择交换生成元}
\begin{equation}\label{eq:generators}
 \begin{aligned}
 \sigma(\theta_1)&=\theta_1^2-2,& \sigma(\theta_2)&=\theta_2,\\
 b(\theta_1)&=\theta_1,& b(\theta_2)&=\theta_2^2-2.
 \end{aligned}
\end{equation}
\tr{They have order three and preserve $R$. Put $J=\langle\sigma\rangle$, $F=E^J=\Q(\theta_2)$, and $R_2=\Z[\theta_2]$. Take $\tau_0=\mathrm{id}_E$ and write $X_i=X_{i,1}$, $Y=Y_J$ for the three representative states in \eqref{eq:states}. Define}
{它们的阶均为三，并保持 $R$。置 $J=\langle\sigma\rangle$，$F=E^J=\Q(\theta_2)$，$R_2=\Z[\theta_2]$。取 $\tau_0=\mathrm{id}_E$，将\eqref{eq:states}中的三个代表状态记为 $X_i=X_{i,1}$、$Y=Y_J$。定义}
\begin{equation}\label{eq:kappas}
 \kappa_z=\prod_{\tau\in G}(\tau\beta)^{3R_z(\tau)},
 \qquad z=X_1,X_2,Y.
\end{equation}
\tr{All exponents are nonnegative integers, and $\kappa_Y\in R_2$. An explicit catalyst is}
{所有指数均为非负整数，且 $\kappa_Y\in R_2$。可明确取催化剂为}
\begin{equation}\label{eq:explicit-catalyst}
 K=C_{\kappa_{X_1}}^{R}\oplus C_{\kappa_{X_2}}^{R}
       \oplus C_{\kappa_Y}^{R_2}.
\end{equation}
\tr{Here the bases are the nine products $\theta_1^i\theta_2^j$ in each $R$ factor and $1,\theta_2,\theta_2^2$ in the final factor. The nonzero multipliers give full flattening rank $21$ at all sites. The output fractional lattices are $\kappa_z^{-1}R$ or $\kappa_Y^{-1}R_2$, whose bases have been absorbed into these integer coefficients.}
{各 $R$ 因子采用九个乘积 $\theta_1^i\theta_2^j$ 为基，最后的因子采用 $1,\theta_2,\theta_2^2$。各乘子非零，所以三站展平秩均为 $21$。相应输出分数格为 $\kappa_z^{-1}R$ 或 $\kappa_Y^{-1}R_2$；其基变换已吸收到这些整数系数中。}
\tr{Writing elements in the product basis and taking $J$-invariants coefficient by coefficient gives $R^J=R_2$. Put $O_c=R\oplus R\oplus R_2$. Evaluation from $R\otimes O_c$ to the split state coordinates has an integer matrix $\Psi$, and $H\Psi^{-1}$ is integral. Indeed, the trace-dual inverse in \eqref{eq:sandwich} preserves $R$ on the free factors, since $H$ times each trace-dual basis element belongs to $R$ by the displayed trace matrices and $R$ is $G$-stable. On the quotient factor it lands in $R^J=R_2$. Extend $\kappa$ equivariantly to every state. For a non-self edge with target embedding $\nu$, \eqref{eq:vector-differences} and $\prod_{\tau\in G}\tau\beta=307$ give}
{按乘积基展开元素并逐系数取 $J$ 不变元，得到 $R^J=R_2$。置 $O_c=R\oplus R\oplus R_2$。由 $R\otimes O_c$ 到分裂状态坐标的取值映射有整数矩阵 $\Psi$，且 $H\Psi^{-1}$ 为整数矩阵。事实上，\eqref{eq:sandwich}中的迹对偶逆公式在自由因子上保持 $R$：上列迹矩阵说明每个迹对偶基元素乘以 $H$ 后属于 $R$，而 $R$ 在 $G$ 下稳定。在商因子上，逆公式的值落于 $R^J=R_2$。将 $\kappa$ 等变地延拓到所有状态。对目标嵌入为 $\nu$ 的非自环边，由\eqref{eq:vector-differences}及 $\prod_{\tau\in G}\tau\beta=307$，得到}
\begin{equation}\label{eq:explicit-ratio}
 \frac{\kappa_{z'}}{\kappa_z}=\frac{307^3}{\nu(\alpha)}.
\end{equation}
\tr{After absorbing the output lattice bases, replace the multiplier $r_i$ in \eqref{eq:maps} by}
{吸收输出格的基以后，将\eqref{eq:maps}中的倍率 $r_i$ 替换为}
\begin{equation}\label{eq:explicit-multipliers}
 r_i'=U^3\frac{\nu(\alpha)\kappa_{z'}}{x_s\kappa_z}
 =\begin{cases}
 1,&\text{\tr{heavy transfer}{重块跨层}},\\
 m,&\text{\tr{ordinary transfer}{普通块跨层}},\\
 U^3\nu(\alpha),&\text{\tr{ordinary self-edge}{普通自环}}.
 \end{cases}
\end{equation}
\tr{These multipliers are integral and equivariant. The same scaled-evaluation argument gives integer input and output matrices. On each split coordinate, $H^3r_i'x_s\kappa_z=D^3\nu(\alpha)\kappa_{z'}$, proving \eqref{eq:exact} for the specific tensor \eqref{eq:explicit-catalyst}.}
{这些倍率均为整且等变。同一个缩放取值论证给出整数输入与输出矩阵。每个分裂坐标满足 $H^3r_i'x_s\kappa_z=D^3\nu(\alpha)\kappa_{z'}$，从而证明这个特定张量\eqref{eq:explicit-catalyst}满足\eqref{eq:exact}。}

\tr{The companion certificate specifies all coefficients of \eqref{eq:explicit-catalyst} and gives the three $1701$-dimensional integer matrices as finite products of explicitly listed integer matrices. Their exact identity follows from a scaled inverse for the evaluation map, the block permutation, and the multiplication identities on each field component. This is also an independent verification of the witness that does not require $R=\OO_E$.}
{配套证书指定\eqref{eq:explicit-catalyst}的全部系数，并将三个 $1701$ 维整数矩阵给为明确列出的整数矩阵的有限乘积。其精确恒等式由嵌入取值映射的缩放逆、块置换及各域分量上的乘法恒等式推出。这也是一份不需要 $R=\OO_E$ 的独立见证核验。}
\tr{For the state construction there are $21$ states, $9^2\cdot21=1701$ matching entries, $9\cdot1701=15309$ valuation inequalities and $2\cdot1701=3402$ generator-equivariance tests. The ordinary transfers from the quotient orbit account for $54$ entries. These finite checks support the explicit instance; the all-parameter proof is Theorems~\ref{thm:main} and \ref{thm:upper}. The other cubic field can be used as the final center factor by interchanging the two group generators.}
{状态构造有 $21$ 个状态、$9^2\cdot21=1701$ 个匹配项、$9\cdot1701=15309$ 条赋值不等式和 $2\cdot1701=3402$ 个生成元等变性测试。商轨道中的普通跨层项占 $54$ 项。这些有限检查支持具体实例；全参数结论依靠定理\ref{thm:main}和\ref{thm:upper}的证明。交换两个群生成元，即可用另一个三次域作为中心的最后一个因子。}

\section*{\tr{Acknowledgements}{致谢}}
\tr{The authors used OpenAI ChatGPT Pro for mathematical development, independent AI-assisted proof review, exact computation and bilingual preparation.}
{作者使用 OpenAI ChatGPT Pro 进行数学推导、独立的 AI 辅助证明复审、精确计算及双语组稿。}

\end{document}